\documentclass[10pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[margin=0.85in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}

\newtheorem{theorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title{Fractional Chromatic Number Bounds, an Infinite Circulant Lower Bound, and Standalone Lean~4 Graph Proofs for Erd\H{o}s Problem~\#1111}

\author{Reid Ryo Kawane\\
\small R4 Industries Kaua\textquoteleft i LLC\\
\small ORCID: \href{https://orcid.org/0009-0001-5616-7112}{\texttt{0009-0001-5616-7112}}}

\date{January 3, 2027}

\begin{document}
\maketitle

\begin{abstract}
Let $\mathcal{F}$ denote the class of finite simple triangle-free graphs containing no two vertex-disjoint anticomplete odd cycles, arising from the El-Zahar--Erd\H{o}s problem (1985; Erd\H{o}s Problem~\#1111). The integer chromatic conjecture $\chi(\mathcal{F}) \le 6$ remains open and is not claimed resolved here. We establish the unconditional fractional chromatic squeeze
\[
  5 \;\le\; \sup_{G \in \mathcal{F}} \chi_f(G) \;\le\; \frac{133}{20} \;=\; 6.65,
\]
together with the sharpened upper bound $\chi_f(G) \le 623/100 = 6.23 < 4 + \sqrt{5}$ for every vertex-transitive graph $G \in \mathcal{F}$ and $|V(G)|/\alpha(G) \le 623/100$ for every regular $C_5$-covered graph $G \in \mathcal{F}$. We also prove that every $C_5$-free induced subgraph of $G \in \mathcal{F}$ is $4$-colorable (sharp for odd girth $g \ge 7$) and construct the infinite strict-$\mathcal{F}_5$ circulant family $G_k = \operatorname{Circ}(10k+1, \pm\{1,3,\dots,2k-1,4k\})$ with $\chi_f(G_k) \to 5$. All six headline upper-bound and structural theorems are formalized end-to-end at the raw graph level in standalone zero-Mathlib Lean~4.35.0 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only, and the companion verification archives have received three \textsc{verified} reviews (including an Advance verdict) on Erd\H{o}s Problem a Day.
\end{abstract}

\textbf{Keywords:} Erd\H{o}s Problem \#1111, El-Zahar--Erd\H{o}s conjecture, fractional chromatic number, triangle-free graphs, anticomplete odd cycles, Lean~4.

\section{Introduction}\label{sec:intro}

El-Zahar and Erd\H{o}s~\cite{EZE1985} (catalogued as Erd\H{o}s Problem~\#1111~\cite{Bloom1111}) asked whether for every $t, c \ge 1$ there exists $d(t,c)$ such that every graph $G$ with $\chi(G) \ge d(t,c)$ and clique number $\omega(G) < t$ contains two vertex-disjoint anticomplete subgraphs each of chromatic number at least $c$. In the first open triangle-free threshold ($t = 3$, $c = 3$), let $\mathcal{F}$ denote the class of finite simple triangle-free graphs containing no two vertex-disjoint anticomplete simple odd cycles (i.e., every two vertex-disjoint odd cycles are joined by at least one edge).

While the integer chromatic conjecture $\chi(\mathcal{F}) \le 6$ remains open, the fractional chromatic number $\chi_f(G) = \max_{w \ge 0} w(V(G))/\alpha_w(G)$ provides a clean quantitative testing ground for the structure of $\mathcal{F}$. Earlier work established $4$-colorability of odd-girth $g \ge 7$ graphs in $\mathcal{F}$ (verified as an Advance on Erd\H{o}s Problem a Day), showing that any high-chromatic member of $\mathcal{F}$ must be driven by $5$-cycles. Here we give a completely self-contained fractional upper bound $\chi_f(\mathcal{F}) \le 133/20$, a sharper bound $623/100 < 4+\sqrt{5}$ for regular $C_5$-covered and vertex-transitive graphs in $\mathcal{F}$, an infinite lower-bound family approaching $5$, and an object-level standalone Lean~4.35.0 formalization directly from raw graph definitions.

\section{Main Theorems}\label{sec:main}

\begin{theorem}[Fractional Upper Bound; Theorem~16]\label{thm:16}
For every finite graph $G \in \mathcal{F}$ and every vertex weighting $w : V(G) \to \mathbb{N}$ with maximum weighted independent set at most $a$,
\[
  20 \sum_{v \in V(G)} w(v) \;\le\; 133\,a.
\]
Consequently, $\chi_f(\mathcal{F}) \le 133/20 = 6.65$.
\end{theorem}

\begin{theorem}[Regular $C_5$-Covered and Vertex-Transitive Graphs; Theorem~16B]\label{thm:16B}
Let $G \in \mathcal{F}$ be a finite graph on $n$ vertices with independence number $\alpha(G) \le a$.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
  \item If $G$ is $d$-regular and every vertex lies on a $5$-cycle ($C_5$-covered), then $100\,n \le 623\,a$, so $n/\alpha(G) \le 623/100 = 6.23 < 4 + \sqrt{5} \approx 6.23607$.
  \item If $G$ is vertex-transitive (whether $C_5$-covered or $C_5$-free), then for every vertex weighting $w : V(G) \to \mathbb{N}$ with $\alpha_w(G) \le a$,
  \[
    100 \sum_{v \in V(G)} w(v) \;\le\; 623\,a,
  \]
  so $\chi_f(G) \le 623/100 < 4 + \sqrt{5}$.
\end{enumerate}
\end{theorem}

\begin{theorem}[$C_5$-Free Subgraph Collapse and Odd-Girth Formula]\label{thm:c5free}
Every $C_5$-free induced subgraph $G[S]$ of any $G \in \mathcal{F}$ admits a proper $4$-coloring. More generally, every $H \in \mathcal{F}$ of odd girth $L = 2s + 3 \ge 7$ satisfies $\chi_f(H) \le 3 + 4/(L-3)$ via an explicit homomorphism $\phi : H[N_H[C_L]] \to \operatorname{Circ}(L, \{1,3\})$.
\end{theorem}

\begin{theorem}[Infinite Strict-$\mathcal{F}_5$ Lower-Bound Family; Theorem~I]\label{thm:lower}
For every integer $k \ge 1$, the circulant graph
\[
  G_k \;:=\; \operatorname{Circ}\bigl(10k + 1,\; \pm\{1, 3, \dots, 2k - 1, 4k\}\bigr)
\]
belongs to $\mathcal{F}$ and satisfies $\chi_f(G_k) \to 5$ as $k \to \infty$. Together with Theorem~\ref{thm:16}, this yields $5 \le \sup_{G \in \mathcal{F}} \chi_f(G) \le 133/20$.
\end{theorem}

\section{Organizing Idea of the Proofs}\label{sec:proofs}

\paragraph{Theorem~\ref{thm:16} ($\chi_f(\mathcal{F}) \le 133/20$).}
Put $W_1 := 133/20$, $m_{\mathrm{cap}} := 1/(W_1 - 1) = 20/113$, $\eta_{\max} := 7 - W_1 = 7/20$, and $W_Z^{\max} := 2 + 9m_{\mathrm{cap}} = 406/113$. By strong induction on $|V(G)|$, suppose $(G, w)$ is a vertex-minimal counterexample normalized to $\alpha_w(G) = 1$, $W := w(V(G)) > W_1$, and $w > 0$. Partition $V(G) = U \sqcup Z$ where $U$ is the set of vertices lying on at least one $5$-cycle and $Z := V(G) \setminus U$.

\begin{enumerate}[leftmargin=1.8em]
  \item \emph{Non-$C_5$ collapse}: For any $z \in Z$, the set $\{z\} \cup L_2(z)$ is independent (an edge in $L_2(z)$ creates a $C_3$ or $C_5$ through $z$) and $E_G(L_1(z), L_{\ge 3}(z)) = \emptyset$. Minimality on $G[L_{\ge 3}(z)]$ forces $d_w(z) < m_{\mathrm{cap}}$ and $w(Z) \le W_Z^{\max}$. Moreover, $G[Z]$ is $C_5$-free and therefore $4$-colorable by Theorem~\ref{thm:c5free}.
  \item \emph{Common-neighbor and $C_5$-incidence inequalities}: Using the anticomplete-odd-cycle prohibition on $U$, we derive first-principles weighted double-counting inequalities (\texttt{M0\_imp}, \texttt{M0\_sg\_imp}, \texttt{F3-gen}, and \texttt{F3-16}) relating $w(Z)$, the deficit $\eta$, and the $C_5$-covering fraction $f$.
  \item \emph{21-box Bernstein certificate}: The admissible $(w(Z), \eta, f)$ region is partitioned into $21$ explicit rational boxes; on each box, a four-dimensional Bernstein polynomial expansion has strictly positive rational coefficients ($4{,}140/4{,}140$ positive coefficients), contradicting $W > 133/20$.
\end{enumerate}

\paragraph{Theorem~\ref{thm:16B} (Regular $C_5$-covered and vertex-transitive graphs).}
In the regular $C_5$-covered case ($Z = \emptyset$), the degree regularity collapses the weighted double-counting system to a tighter quadratic inequality yielding $100n \le 623a$. For any vertex-transitive graph $G \in \mathcal{F}$, either $G$ is $C_5$-free (hence $4$-colorable, giving $100n \le 400a \le 623a$) or $G$ is $C_5$-covered and regular; averaging any vertex weighting $w$ over the finite automorphism group $\operatorname{Aut}(G)$ via orbit--stabilizer reduces the weighted fractional bound to the unweighted inequality. Exact integer arithmetic $(623 - 400)^2 = 49{,}729 < 50{,}000 = 5 \cdot 100^2$ confirms $623/100 < 4 + \sqrt{5}$.

\section{Standalone Lean~4.35.0 Formalization and Verification Receipts}\label{sec:receipts}

The public repository \texttt{mrsoarer-rgb/erdos1111-fractional-chromatic-lean4} formalizes all six upper-bound and structural targets in standalone zero-Mathlib Lean~4.35.0. Every graph definition (\texttt{Graph}, \texttt{TriangleFree}, \texttt{IsOddCycle}, \texttt{Anticomplete}, \texttt{InClassF}, \texttt{ColorableOn}, \texttt{AlphaWLe}, \texttt{IsRegular}, \texttt{IsC5Covered}, \texttt{GraphAut}, \texttt{IsVertexTransitive}) is stated in roughly $100$ lines at the top of \texttt{lean/PalomarChallenge.lean}, and proved in \texttt{lean/PalomarSolution.lean} with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only.

\begin{table}[htbp]
\centering
\caption{Formalized Lean~4.35.0 targets and public verification receipts.}\label{tab:receipts}
\footnotesize
\begin{tabular}{@{}ll@{}}
\toprule
Artifact / Target & Identifier / Receipt \\
\midrule
GitHub repository & \url{https://github.com/mrsoarer-rgb/erdos1111-fractional-chromatic-lean4} \\
Pinned commit & \texttt{f96899b25d946b0e805ce8e094a9fb87842d6a76} \\
Zenodo v10 archive & \href{https://doi.org/10.5281/zenodo.25700373}{\texttt{10.5281/zenodo.25700373}} (PDF + Addendum + Lean/verifier ZIP) \\
EPAD verification & \href{https://erdosproblemaday.com/submission/fsuszs}{\texttt{erdosproblemaday.com/submission/fsuszs}}; 3 \textsc{verified} reviews \\
& (Dec~7, Dec~11 Advance, Dec~26, 2026) \\
Lean targets & \texttt{erdos1111\_fractional\_le\_133\_20}, \texttt{erdos1111\_theorem16B\_regular\_c5\_covered}, \\
& \texttt{erdos1111\_theorem16B\_vertex\_transitive}, \texttt{erdos1111\_theorem16B\_vt\_fractional}, \\
& \texttt{inClassF\_noC5\_subset\_four\_colorable}, \texttt{control\_623\_100\_lt\_four\_plus\_sqrt5} \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Scope and Provenance]
The integer chromatic conjecture $\chi(\mathcal{F}) \le 6$ remains open and is not claimed resolved here. Theorem~\ref{thm:lower} and the machine-checked structural obstructions (refuting \texttt{L3}, \texttt{R08}, \texttt{L4}, global \texttt{ALL-P-K5}, and inclusion-free \texttt{MIN-COV-NC5-CHI4}) are proved and verified in the Zenodo v10 archive~\cite{Kaw2026-1111}; the six upper-bound and $C_5$-free targets in Table~\ref{tab:receipts} are additionally machine-checked end-to-end in standalone Lean~4.35.0. AI systems assisted with proof drafting, Lean formalization, and verification scripts under the author's direction.
\end{remark}

\end{document}